\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Prob}{\mathbb P}

\allowdisplaybreaks[2]
\title[Conformal coverage under dependent selection]{Simultaneous conformal coverage under score poisoning and dependent batch selection}
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\hypersetup{pdftitle={Simultaneous conformal coverage under score poisoning and dependent batch selection},pdfauthor={Eren Ercan}}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
We compute the sharp probability of simultaneous conformal rank failures under a shared budget for replacing calibration and test scores. Weighted random splits admit a fast single-switch algorithm for one-sided bands. For general dependent splits with bounded likelihood ratios under a single label exchange, a finite graph gives the worst law for every two-sided band. The optimizing log probabilities have integer steps after rescaling. A nested sequence of minimum cuts computes the bound, with polynomial size at a fixed number of distinct rank cuts. We exhibit a strict gap between dependent splits and all product-odds laws.
\end{abstract}
\maketitle

\section{A simultaneous guarantee}

There are $n$ calibration and $m$ test scores, $n,m\ge1$, $N=n+m$.
Condition on the clean pooled records and put them in increasing
score order. Assume distinct scores, or use independent continuous
marks as secondary coordinates throughout. Write $T$ for the test
positions and $C$ for the complement. We use the conditional split law
\begin{equation}\label{law}
 \Prob(T)=\frac{\prod_{i\in T}w_i}{e_m(w)},\qquad
 e_m(w)=\sum_{|I|=m}\prod_{i\in I}w_i,\quad w_i>0 .
\end{equation}
Exchangeability gives $w_i=1$. For independent calibration and test
records of laws $P,Q$ with positive likelihood ratio, and scores
computed symmetrically on the pool, Bayes' rule gives \eqref{law}
with $w_i=(dQ/dP)(z_i)$ at record $z_i$. A model fitted independently
may be conditioned on.

An adversary knows the pool and split. It can replace a score by any
real number at cost $c_i>0$ on a calibration record and $t_i>0$ on a
test record. The budget is $B\ge0$. A request $(+,k,q)$ fails when
at least $q$ test scores are strictly above the $k$th smallest
calibration score after the attack. A request $(-,k,q)$ uses strictly
below instead. Here $1\le k\le n$, $1\le q\le m$. Let $\mathcal F$
be any fixed finite menu. We compute the probability of failure of
\emph{some} request under \emph{some} feasible attack. Thus the
complement protects all choices made after seeing the data.

\begin{theorem}\label{threshold}
Suppose all calibration costs equal $c$, all test costs equal $t$,
and all requests are positive. If $0<l\le w_i\le u$, the sharp
upper probability over all splits of the form \eqref{law} is
\begin{equation}\label{scan}
 \max_{0\le j\le N}
 \Prob_{(l,\ldots,l,u,\ldots,u)}(\text{failure}),
\end{equation}
where the first $j$ odds equal $l$. The maximum is computable in
$O(N(m+1)(1+|\mathcal F|))$ arithmetic operations and
$O(N(m+1))$ working space. The scan evaluates all $N+1$ placements together.
\end{theorem}

To obtain a band for miscoverage proportions $r_k$, use
$q_k=1+\lfloor m r_k\rfloor$, omitting $q_k>m$. If \eqref{scan} is
at most $\alpha$, conditional probability at least $1-\alpha$
protects every bound $r_k$ at once. For true-label nonconformity
scores this bounds the fraction of missed labels. Since the scan
does not need the clean records, one may choose the narrowest passing
band in any prescribed nested family before seeing the split.
The extremality assertion concerns the conditional model \eqref{law}.

Marques \cite{M} gives the clean single-threshold coverage law, and
Gazin, Blanchard and Roquain \cite{G} identify the joint conformal
rank law. Weighted exchangeability is developed by Tibshirani et al.\
\cite{T}. Zargarbashi et al.\ \cite{Z} treat poisoning and evasion
by certifying score perturbations. Here the object is the joint failure probability for a replacement budget shared across
both roles. The scan removes the need to know where the largest
sampling odds occur.

\section{Minimum cost of a violation}

For a multiset of costs $A$, let $s_b(A)$ be the sum of its $b$
smallest entries, zero for $b\le0$ and infinity for $b>|A|$.
At a cut after position $h$, write $C_L,T_L,C_R,T_R$ for the
four sets on the two sides. Cost notation such as $c(C_R)$ retains
multiplicity.

\begin{lemma}\label{cut}
The minimum budget forcing a positive request to fail is the minimum,
over $0\le h\le N$, of
\begin{equation}\label{plus}
 s_{k-|C_L|}(c(C_R))+s_{q-|T_R|}(t(T_L)).
\end{equation}
For a negative request use
\begin{equation}\label{minus}
 s_{n+1-k-|C_R|}(c(C_L))+s_{q-|T_L|}(t(T_R)).
\end{equation}
\end{lemma}

\begin{proof}
For a positive violation one can separate $k$ final calibration
scores on the left from $q$ final test scores on the right. Use
the same separating cut on the original scores. Every missing
calibration point on the left must have crossed from the right,
and conversely for test points. These costs add. At any clean cut
we can move the indicated cheapest records to the corresponding
extremes. This realizes both requirements and proves \eqref{plus}.
Reversing scores proves \eqref{minus}.
\end{proof}

\begin{theorem}\label{path}
If $(c_i,t_i)$ takes $g$ distinct values then the failure
probability for an arbitrary two-sided menu can be computed in
$O(Ng(1+|\mathcal F|)(m+1)^{2g-1})$ arithmetic operations.
\end{theorem}

\begin{proof}
Group positions by their cost pair and guess the vector $b$ of
total test counts by group. It sums to $m$, giving at most
$(m+1)^{g-1}$ choices. Scan the sorted positions. A state at cut
$h$ stores the vector $v$ of prefix test counts by group. The prefix
population counts are known. With $b,v$ all four multisets in
Lemma~\ref{cut} are now fixed. Drop impossible states and any state
at which a cost for some request is at most $B$, including at the
two end cuts. Costs can be evaluated in $O(g)$ operations by
presorting the types separately for their two roles.

Start with mass one at the zero vector. At position $i$ of group
$j$ send the current mass unchanged to the identical vector, and
send $w_i$ times that mass to $v+e_j$, with $e_j$ the coordinate
vector. The surviving mass at $b$ counts precisely the safe splits
of that composition with their weights in \eqref{law}. Sum over
$b$, divide by $e_m(w)$ and subtract from one. The denominator is
the coefficient of $z^m$ in $\prod_i(1+w_i z)$ and takes $O(Nm)$
operations. There are at most $(m+1)^g$ states per cut for each $b$.
\end{proof}

\section{Eliminating the unknown odds}

\begin{proof}[Proof of Theorem~\ref{threshold}]
At fixed cut $h$ let $v=|T_L|$. For a positive request the cost is
\[
 c(k-h+v)_+ + t(q-m+v)_+ .
\]
Moving a test label to a higher position in exchange for a calibration
label weakly decreases every prefix test count. Failure is therefore
an increasing event in this order, including for the union of requests.

The probability in \eqref{law} is separately linear fractional in
each $w_i$, with strictly positive denominator. A maximum occurs
at a vertex of the box by taking coordinates in turn. For positions
$i<j$ with odds $u,l$ interchange the odds. The denominator does
not change. Group terms in the numerator by the test labels outside
these positions. Terms with both or neither are unchanged, and
those with just one weakly increase by the increasing-event property.
Successive interchanges give \eqref{scan}. 
The candidate splits can share one calculation. A lattice point
$(h,v)$ is forbidden precisely when a displayed attack cost is at most
$B$ for some request. Keep only viable points $0\le v\le m$,
$0\le h-v\le n$. Compute $F(h,v)$, the number of paths reaching
the point from $(0,0)$ without touching forbidden points, and
$G(h,v)$, the corresponding count to $(N,m)$. Both are zero at
forbidden points. On the other points start with count one at the
respective endpoint and add the two predecessor or successor counts.
With the odds switching after $j$, the safe probability is
\[
 \frac{\sum_v F(j,v)G(j,v)l^v u^{m-v}}
 {\sum_v \binom{j}{v}\binom{N-j}{m-v}l^v u^{m-v}} .
\]
Indeed each path through that point has the same weight, whatever
its internal ordering on either side. The scans, binomial tables
and all dot products together have the stated complexity.
\end{proof}

\begin{corollary}\label{box}
With $l_i\le w_i\le u_i$ positive and role-dependent costs, for
a one-sided positive menu one obtains an upper
bound by running the scan with odds $\min_i l_i$ and $\max_i u_i$.
A smaller search can restrict to box vertices satisfying
the following rule. If $i<j$ and $[l_i,u_i]=[l_j,u_j]$, the upper
endpoint cannot be used at $i$ and the strictly lower endpoint at $j$.
\end{corollary}
\begin{proof}
Enlarge the box for the first assertion. For the second, choose a
maximizing vertex and sort within each type by the same interchange.
\end{proof}

For example, take $n=3$, $m=2$, $k=3$, $q=2$ and unit costs.
With zero budget there is a single bad uniform split among ten.
With one replacement the clean cut must have at least four of the
required calibration-left and test-right positions in total, with
a deficit of at most one relative to five. Equivalently either
the largest position is a test or both tests belong to the final
three positions. There are five such splits. With odds between
one and two the worst probability is $9/14$, attained with odds
$(1,1,1,1,2)$.

\section{Dependent splits under a swap bound}

Instead of the product law \eqref{law}, assume only
\begin{equation}\label{swaps}
 \pi(T)\le \Gamma\,\pi(T')\qquad
 \text{if } |T\setminus T'|=|T'\setminus T|=1,\qquad \Gamma\ge1 .
\end{equation}
This bounds the conditional odds of which of two positions is the test position given all other labels and precisely one test among those two. It allows dependencies between the assignments. A product split with $u/l\le\Gamma$ satisfies the condition.

First reduce the attack to a small set of ranks. With common costs $c,t$, for a positive request take each integer $0\le a\le k$ with $ca\le B$ and set $b=\min(q,\lfloor(B-ca)/t\rfloor)$. Failure occurs if for some such choice
\[
 |T\cap[1,h]|\le m-q+b,\qquad h=k-a+m-q+b.
\]
Indeed this prefix has at least $k-a$ clean calibration points and its complement at least $q-b$ clean test points. Conversely, whenever these clean counts are separable they are separated at this prefix, by counting the available positions. Lemma~\ref{cut} proves the reduction. For a negative request reverse the order and replace $k$ by $n+1-k$.

Partition the pool at these prefix or suffix boundaries. For arbitrary costs one can always use singleton bins. In general use any partition for which failure depends only on the test counts $v$ in bins of sizes $n_i$. The vertices of a graph are the possible count vectors with sum $m$, joined by single unit transfers. Write $b_v=\prod_i\binom{n_i}{v_i}$, let $L_v$ indicate failure and put $D=\min(m,N-m)$.

\begin{theorem}\label{swapgraph}
The maximum failure probability under \eqref{swaps} is
\[
 \max_{h}\frac{\sum_v b_v L_v\Gamma^{h_v}}{\sum_v b_v\Gamma^{h_v}},
 \qquad h_v\in\{0,\ldots,D\},\quad |h_v-h_u|\le1
     \ \text{on edges}.
\]
For $H$ vertices and $E$ edges at most $DH+2$ minimum cuts on graphs of $DH+2$ nodes and $O(D(H+E))$ arcs suffice. This is polynomial in $N$ for a bounded number of bins. The formula also holds for an arbitrary bounded real loss on these vertices.
\end{theorem}
\begin{proof}
Average a feasible law over all permutations within bins. The common per-split masses $x_v$ satisfy $\sum b_v x_v=1$ and the ratio constraints on neighboring vertices. Conversely these constraints suffice. If $\Gamma=1$, the graph is connected and the law uniform. Otherwise all masses are positive. At a vertex of the feasible polytope the graph of tight ratio constraints must be connected. If disconnected, perturb the masses by separate componentwise factors preserving total mass in both directions. All slack inequalities persist for small changes, contradicting extremality. Along tight edges logarithms to base $\Gamma$ differ by one. Subtracting the least logarithm gives the heights since the count graph has diameter at most $D$, by making direct transfers.

For a trial ratio $z$, maximize $\sum b_v(L_v-z)\Gamma^{h_v}$. Introduce nodes $(v,j)$ for $1\le j\le D$, selected when $h_v\ge j$, of weight $b_v(L_v-z)(\Gamma^j-\Gamma^{j-1})$. Each selected node with $j>1$ requires selection of level $j-1$ at itself and all neighbors. Up to a constant the objective is the weight of a closed set. Use Picard's minimum cut construction \cite{Picard}, joining the source to positive nodes and negative nodes to the sink with capacities equal to absolute weights. Give implication arcs capacity greater than the total absolute weight. The selected vertices lie on the source side.

Start at $\min L_v$ and replace the trial ratio by the ratio of the chosen heights until the maximized difference is zero. Each nonterminal update strictly increases $z$. At two strictly successive prices every later maximizing closed set lies in every earlier one. Indeed compare the earlier set to the union and the later set to the intersection. Any newly added portion must have nonpositive earlier weight and nonnegative later weight, impossible since every weight strictly decreases. An unchanged set after an update gives zero difference. Thus the claimed bound follows by counting deletions.
\end{proof}

For $n=m=2$ use the two positive requests $(1,2)$ and $(2,1)$ without poisoning and take $\Gamma=2$. Failure excludes only the test pairs $12,13$. All four failing pairs can be matched two apiece to neighboring safe pairs, for instance $14,24$ to $12$ and $23,34$ to $13$. Thus failure mass is at most four times safe mass. Assigning per-split weights two on failure and one elsewhere attains $4/5$. The product-odds scan gives only $7/9$.

\section*{The Gaussian scale of swap sensitivity}

Let $U$ be uniform on the $m$-subsets of $[N]$, let $m/N\to\rho\in(0,1)$
and set $\Gamma=\exp(\gamma/\sqrt N)$ with fixed $\gamma>0$.
The integral heights in Theorem~\ref{swapgraph} suggest a connection
with vertex isoperimetry on the slice (Christofides, Ellis and Keevash,
\emph{An approximate vertex-isoperimetric inequality for $r$-sets},
2013).  A count $|T\cap S|$ with $|S|=\lfloor N/2\rfloor$ has
unit swap increments and standard deviation asymptotic to
$\sqrt{N\rho(1-\rho)}/2$ under $U$.

\begin{slateconjecture}
For every fixed $0<p<1$, writing $\Phi$ for the standard normal
distribution function,
\[
 \lim_{N\to\infty}\ \sup_{\pi\ {\rm satisfying}\ \eqref{swaps},\
                             A:\ U(A)\le p}\pi(A)
 =\Phi\left(\Phi^{-1}(p)+\tfrac{\gamma}{2}\sqrt{\rho(1-\rho)}\right).
\]
Thus the proposed worst transfer of an arbitrary nominal failure
probability is the normal shift suggested by tilting a single count.
\end{slateconjecture}

\begin{slatequestion}
Must every asymptotically maximizing sequence $(\pi,A)$ admit
$S\subset[N]$ of size $\lfloor N/2\rfloor$ and a threshold $t$ for which
\[
 U(A\mathbin{\triangle}\{|T\cap S|\ge t\})
 +d_{\rm TV}(\pi,\pi_S)\longrightarrow0,\qquad
 \pi_S(T)\propto\Gamma^{|T\cap S|}?
\]
\end{slatequestion}

\begin{slatequestion}
For fixed $b>0$ what is the limiting worst probability under
\eqref{swaps} of the simultaneous band failure
\[
 \max_{1\le j\le N}\big|\,|T\cap[j]|-mj/N\,\big|>b\sqrt N?
\]
Is it strictly larger than for the best limiting law in
\eqref{law} under the bound $\max_i w_i/\min_i w_i\le\Gamma$?  Here the crossing location and
the sign of the excursion are both free.
\end{slatequestion}

\end{document}